\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\frp}{\mathfrak{p}}
\newcommand{\frq}{\mathfrak{q}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Norm}{\mathrm{N}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Klein}{L_{\mathrm{Klein}}}
\newcommand{\Pent}{L_5^{\mathrm{pent}}}

\title{Minimal shells and Hecke operators on unimodular Hermitian lattices over
$\Z[\zeta_5]$ and $\Z[\zeta_7]$}
\author{Kyle Cain}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We determine the split Hecke eigenvalue on the nonconstant eigenline
in the standard unimodular genus of rank four over $\mathbb Z[\zeta_5]$.
At every split prime of norm $r$ it is $r^2+r+a_r(f)$,
where $f(\tau)=\eta(\tau)^4\eta(5\tau)^4$. It exceeds the tempered
bound at every such prime. The proof identifies a difference of
two theta series with the quadratic base change of $f$ to
$\mathbb Q(\sqrt5)$. We also compute the three-class neighbor
matrix in rank five over $\mathbb Z[\zeta_5]$ at norm $11$ and
the five-class matrix in rank four over $\mathbb Z[\zeta_7]$
at norm $8$. In each of these matrices exactly one nonconstant eigenvalue
exceeds the tempered bound. Across four genera we determine
the spherical and complex projective design strengths of all
twelve minimal shells.
\end{abstract}

\section{Introduction}\label{sec:intro}

How much of a Hecke operator can one recover by counting vectors
of a single norm? In the standard unimodular genus of rank four
over $\Z[\zeta_5]$ there are two classes. One has $40$ vectors
of Hermitian norm one, and the other has none. Counting these
vectors in the neighbors of each lattice determines the
nonconstant eigenvalue. Subtracting the two counts identifies
the part of the eigenvalue that varies with a modular form.

\begin{theorem}\label{thm:all-split}
Let $\frp$ be a prime of $\Q(\zeta_5)$ above a prime of
$\Q(\sqrt5)$ split in $\Q(\zeta_5)$. Put $r=\Norm\frp$.
On the nonconstant eigenline of the standard rank-four genus,
the neighbor operator of Section~\ref{sec:hecke} has eigenvalue
\[
 \lambda_r=r^2+r+a_r(f),\qquad
 f(\tau)=\eta(\tau)^4\eta(5\tau)^4
 =\sum_{j\ge1}a_j(f)e^{2\pi i j\tau}.
\]
In particular $\lambda_r>4r^{3/2}$ at every such prime.
\end{theorem}

We prove Theorem~\ref{thm:all-split} in Section~\ref{sec:basechange}.
The normalized difference of the two Hilbert theta series is a
cusp form of parallel weight four and level $(\sqrt5)$. Two units
of the icosian order suffice to bound the dimension of this space
by one. Quadratic base change then identifies the form.

The same lattices also illustrate how taking the trace changes
the geometry of a minimal shell. The $120$ roots of $H_4$ form a
spherical $11$-design in dimension four \cite[Table~1]{CK}.
Extending scalars to $\Z[\zeta_5]$ and taking the trace gives a
lattice of dimension sixteen. Its $600$ minimal vectors form a
spherical $3$-design but fail the fourth moment test.

Let $q$ be an odd prime, $K=\Q(\zeta_q)$, $F=K^+$ and
$g=[F:\Q]=(q-1)/2$. Write $\OO=\Z[\zeta_q]$ and let a bar denote
complex conjugation. We use column vectors and write
$h(x,y)=x^*Gy$, where $x^*=\bar x^\top$. Let $I_n$ denote $\OO^n$
with its standard Hermitian form. Write $\mathcal G_{q,n}$ for the
set of $\OO$-linear isometry classes of lattices in $K^n$ locally isometric to
$I_n$ at every place of $F$. All automorphisms in this paper are
$\OO$-linear isometries.

For a lattice $L$ in this genus, let $L_{\Z}$ denote the underlying
$\Z$-module with bilinear form $B(x,y)=\Tr_{K/\Q}h(x,y)$. Put
\[
 m(L)=\min_{0\ne v\in L} B(v,v),\qquad
 S(L)=\{v\in L:B(v,v)=m(L)\}.
\]
We call $h(v,v)$ the Hermitian norm and $B(v,v)$ the trace norm.
Our norm convention thus gives squared lengths. The Hermitian norm
takes values in $F$, whereas the trace norm is an even integer.

Greenberg and Voight \cite{GV} describe the computation of Hecke
operators by neighbors for definite classical groups. Dummigan and
Sch\"onnenbeck \cite{DS} study the Hecke eigenforms of the twenty
classes of rank twelve over the Eisenstein integers and propose
Arthur parameters for them. In our rank-four example the two
classes can be distinguished by a single representation number.
This allows us to determine the first split Hecke eigenvalue at
every split place without identifying a global Arthur parameter.

Kirschmer's classification of definite Hermitian genera of class
number at most two \cite[Theorem~8.3.2 and the tables that follow]{Kir}
covers $\mathcal G_{5,4}$ and $\mathcal G_{7,3}$. We include
these genera to compare their minimal shells with those in the
next rank and to compute the split Hecke action in the same bases.
The larger class lists comprise the three rows for $(5,5)$ and the
five rows for $(7,4)$ in Table~\ref{tab:master}. For these classes
we determine both design strengths and all neighbor multiplicities
at split primes of norms $11$ and $8$, respectively. In rank five
a count of representations across a row suffices to complete the
matrix. In rank four over $\Z[\zeta_7]$ three classes represent
no unit vector, so we distinguish their neighbors by the size of
the minimal shell. For comparison we compute the rank-four action
over $\Z[\zeta_5]$ directly at norms $11$, $31$, $41$, $61$, $71$ and $131$.
We give a common verification of the four lists by the mass formula.

\begin{theorem}\label{thm:master}
Table~\ref{tab:master} gives one representative of each class in the
four indicated genera. Each representative is isometric to its
complex conjugate. The last two columns give the design strengths
of the minimal shell, with the conventions of
Section~\ref{sec:designs}.
\end{theorem}

\begin{table}[htbp]
\centering
\begin{tabular}{@{}clrrrrr@{}}
\toprule
$(q,n)$ & $L$ & $m(L)$ & $|S(L)|$ & $|\Aut(L)|$ & $t_{\C}$ & $t_{\R}$\\
\midrule
$(5,4)$ & $I_4$ & 4 & 40 & $240{,}000$ & 1 & 3\\
 & $L_{H_4}$ & 8 & 600 & $72{,}000$ & 1 & 3\\
\midrule
$(5,5)$ & $I_5$ & 4 & 50 & $12{,}000{,}000$ & 1 & 3\\
 & $I_1\oplus L_{H_4}$ & 4 & 10 & $720{,}000$ & 0 & 1\\
 & $\Pent$ & 8 & 500 & $150{,}000$ & 1 & 3\\
\midrule
$(7,3)$ & $I_3$ & 6 & 42 & $16{,}464$ & 1 & 3\\
 & $\Klein$ & 12 & 294 & $2{,}352$ & 2 & 3\\
\midrule
$(7,4)$ & $I_4$ & 6 & 56 & $921{,}984$ & 1 & 3\\
 & $L_1$ & 12 & 336 & $8{,}064$ & 1 & 3\\
 & $I_1\oplus\Klein$ & 6 & 14 & $32{,}928$ & 0 & 1\\
 & $L_3$ & 12 & 168 & $1{,}344$ & 1 & 3\\
 & $L_4$ & 12 & 294 & $4{,}116$ & 0 & 1\\
\bottomrule
\end{tabular}
\caption{Minimal shells and automorphism orders. The column $t_{\C}$
refers to complex projective space at each embedding of $K$.
The column $t_{\R}$ refers to the trace lattice in dimension $2gn$.}
\label{tab:master}
\end{table}

The two shells of size $294$ illustrate why the ambient space matters.
The shell of $\Klein$ spans $K^3$, whereas that of $L_4$ lies in a
hyperplane in $K^4$. In particular, the latter cannot be a tight
frame in dimension four.

The shell counts play two roles. Their moments determine the design
strengths in Section~\ref{sec:designs}. Their cardinalities also
identify the destination classes in the neighbor computation of
Section~\ref{sec:hecke}. For example, the three classes in rank five
over $\Z[\zeta_5]$ have $50$, $10$ and $0$ vectors of Hermitian norm
one. Counting these vectors over an entire row gives a linear
equation for its entries.

Two properties of the class lists enter the calculation. Conjugation
fixes each class, so the split neighbor matrices are self-adjoint
for the mass inner product. The mass formula also checks that the
lists are complete. In the final section we ask how far these
properties extend. We prove conjugation invariance in rank two
over any CM field of class number one and give a divisibility
criterion for the numerator of the mass in even rank.

\section{Representatives}\label{sec:constructions}

For $q=5,7$ we use the power basis $1,\zeta_q,\ldots,\zeta_q^{q-2}$.
The trace matrix of $I_1$ is $qI_{q-1}-J_{q-1}$, where $J_{q-1}$
has every entry equal to one. Its determinant is $q^{q-2}$.
For a Gram matrix $G$ the determinant acquires a factor
$\Norm_{K/\Q}(\det G)$, which is one for a unimodular lattice.
Thus the trace lattice has determinant $q^{n(q-2)}$ and is even
since $B(v,v)=2\Tr_{F/\Q}h(v,v)$.

\subsection{Neighbors}
We use the neighbor construction described by Greenberg and Voight
\cite[Section~4]{GV} at split primes and give the formula also for
the ramified primes used below.
For a prime element $\pi$ and a vector $v\in L$ primitive at
$(\pi)$ with $h(v,v)\in\pi\bar\pi\OO$, put
\[
 L(\pi,v)=\{x\in L:h(v,x)\in\bar\pi\OO\}+\OO\,v/\pi .
\]
Indeed, the congruence makes the two summands pair integrally.
For unimodular $L$ the first summand has index
$|\Norm_{K/\Q}(\pi)|$ in $L$ by primitivity. Adjoining $v/\pi$
enlarges it by the same index. Hence $L(\pi,v)$ is unimodular
and spans the same Hermitian space. At split places unimodular
lattices are isometric by duality between the two factors.
At unramified nonsplit places there is a unique unimodular class
in this space, and at the ramified places here the residue
characteristic is odd and the determinant class determines the
unimodular class \cite[Section~2.1]{TY}. These local facts give
membership in the genus.

At a split prime the neighbor depends only on the line spanned
by $v$ modulo $\pi L$. Indeed, let $w=av+\pi z$ be another
admissible lift, with $a$ a unit modulo $\pi$. The two congruence
sublattices coincide, since $h(w,x)\equiv\bar a h(v,x)$
modulo $\bar\pi$. Reducing $h(w,w)-a\bar a h(v,v)$ modulo
$\pi$ gives $a\bar\pi h(z,v)\equiv0$. As $\pi$ and $\bar\pi$
are coprime, $h(v,z)\in\bar\pi\OO$. Thus $w/\pi$ and $av/\pi$
agree modulo the common sublattice. They generate the same
quotient as $v/\pi$, since this quotient is killed by $\pi$.

\subsection{The fifth cyclotomic field}
Put $\phi=-\zeta_5^2-\zeta_5^3=(1+\sqrt5)/2$ at the chosen embedding.
Let $L_{H_4}$ be generated by the columns of $B_0$ in the standard
space, where
\[
    2 B_0 = \begin{pmatrix}
      2\phi & -2\phi & 2 & -\phi \\
      2\phi & 0 & -2 & \phi \\
      0 & 2\phi & 0 & -\phi \\
      0 & 0 & 0 & 2 - \phi
    \end{pmatrix},\qquad
 C=\begin{pmatrix}2&-1&0&0\\-1&2&-1&0\\0&-1&2&-\phi\\0&0&-\phi&2\end{pmatrix}.
\]
Here $C$ is the Gram matrix of simple roots of $H_4$.
For $D_0=\operatorname{diag}(\phi,\phi,1,1)$ we have
$B_0^*B_0=D_0 C D_0$ and $\det C=5-3\phi=\phi^{-4}$.
This gives an integral Gram matrix of determinant one.
Since $B_0$ is invertible over $K$, the same local classification
applies.

For $\pi_5=1-\zeta_5$ take $\Pent=I_5(\pi_5,(1,1,1,1,1)^\top)$.
The norm of the defining vector is $5=(3-\phi)(2+\phi)$ and
$\pi_5\bar\pi_5=3-\phi$. If $\mu_r$ denotes the group of $r$th
roots of unity, the vectors
\[
 \xi(e_i-\zeta_5^a e_j),\qquad
 \xi\in\mu_{10},\quad 1\le i<j\le5,\quad 0\le a<5,
\]
give all $500$ minimal vectors by the count in Table~\ref{tab:master}.
At trace norm $10$ there are $1{,}300$ vectors of each Hermitian
norm $3-\phi$ and $2+\phi$.

\subsection{The seventh cyclotomic field}
Set $\pi_2=\zeta_7+\zeta_7^2+\zeta_7^4$ and $\pi_7=1-\zeta_7$.
Then $\pi_2\bar\pi_2=2$ and $\Norm_{K/\Q}(\pi_2)=8$.
The remaining representatives, apart from orthogonal sums, are
\begin{align*}
 \Klein &= I_3(\pi_2,(1,1,1+\pi_2)^\top),\\
 L_1 &= I_4(\pi_2,(1,1,1,1)^\top),\\
 L_3 &= L_1(\pi_7,(1,1,1,0)^\top),\\
 L_4 &= I_4(\pi_7,(1,1,1,2)^\top).
\end{align*}
In the definition of $L_3$ the coordinates refer to the ordered
basis of $L_1$ before basis reduction. Explicitly, put
$u=(1,1,1,1)^\top$ and let $c$ be the remainder of $1$ modulo
$\bar\pi_2\OO$ obtained by reducing from left to right with the
row Hermite normal form of the ideal in the power basis (nonnegative
remainders). The ordered basis is
\[
 u/\pi_2,\quad e_3-ce_1,\quad e_4-ce_1,\quad \bar\pi_2 e_1 .
\]
Indeed, the congruence sublattice has the same basis with $e_2-ce_1$
in the first position, and $u$ has first coordinate one in that basis.
For $L_4$ we also
use the shell of trace norm $14$. Its $168$ vectors divide equally
among the three conjugates of $\pi_7\bar\pi_7$.

\section{Enumeration and completeness}\label{sec:aut-mass}

\subsection{Minimal vectors and automorphisms}
We describe the computations used in the proof of
Theorem~\ref{thm:master}. For each representative we form the trace
Gram matrix $G_{\Z}$. After lattice reduction we check the integral
change of basis $T$ by verifying $\det T=\pm1$ and
$TG_{\Z}T^\top=G_{\rm red}$. A rational triangular factorization
$G_{\rm red}=R^\top\operatorname{diag}(d_i)R$ with $d_i>0$
writes the norm as a sum of squares with rational coefficients.
Fincke--Pohst enumeration then gives every vector up to the
reported minimum, including the minimum itself. At each step the
remaining norm bound gives a finite interval for the next integer
coordinate. Integer square roots suffice to determine its endpoints.

For $I_n$ the norm-one vectors are precisely $\xi e_i$ with
$\xi\in\mu_{2q}$. Hence $\Aut(I_n)$ is the monomial group of order
$(2q)^n n!$. In each displayed sum $I_1\oplus L'$ the norm-one
vectors span the first summand, so the order is $2q\,|\Aut(L')|$.

For the other representatives we choose $n$ vectors in the minimal
shell that form a basis over $K$. For $L_4$ we include the shell of
trace norm $14$ in the search because the minimal vectors span only
three dimensions over $K$. We enumerate possible images of the
ordered basis by matching Hermitian inner products successively.
If $P$ and $P'$ are the matrices of the basis and its proposed image,
the only possible isometry is $U=P'P^{-1}$. We require
$U\in\GL_n(\OO)$ and $U^*GU=G$. The integrality check is necessary
because a basis over $K$ need not generate $L$ over $\OO$.
One can count by first finding the orbit of the first vector and
then enumerating its stabilizer. Every automorphism preserves the
shells used in this search, so the procedure exhausts the group.

\subsection{The mass formula}
Write $M_{q,n}=\sum_{[L]\in\mathcal G_{q,n}}|\Aut(L)|^{-1}$.
We use the mass formula for unimodular Hermitian lattices
\cite[Theorem~2.3.4]{TY}. For the identity matrix this formula
goes back to Hashimoto and Koseki, as noted in \cite[p.~3]{TY}.
For a character $\chi$ modulo $q$, let
$L^*(s,\chi)$ denote the Dirichlet $L$-function of its inducing
primitive character. In particular, $L^*(s,1)=\zeta(s)$.
In our notation the formula becomes
\begin{equation}\label{eq:mass}
 M_{q,n}=2^{-gn}r_{q,n}
 \prod_{j=1}^n\ \prod_{\substack{\chi\bmod q\\\chi(-1)=(-1)^j}}
 |L^*(1-j,\chi)|,\qquad
 r_{q,n}=\begin{cases}
 1 & n\text{ odd},\\
 q^m+(-1)^{gm} & n=2m .
 \end{cases}
\end{equation}
Indeed, $2$ is unramified in $F$, and exactly one finite place
ramifies in $K/F$. Its residue field is $\F_q$. In even rank the
local factor is $q^m+1$ if $(-1)^m$ is a local norm and $q^m-1$
otherwise. For units this is the square test in $\F_q^\times$,
giving the indicated sign. The global factors are $\zeta_F(s)$
for even $j$ and $\zeta_K(s)/\zeta_F(s)$ for odd $j$. Factoring
these into Dirichlet $L$-functions gives the two parity classes
in~\eqref{eq:mass}.

For clarity, the computation of the character products uses only
rational determinants. Choose a generator $a$ of $\F_q^\times$
and let $u_t$ be the least positive residue of $a^t$. Form
\[
 P_j(X)=-\frac{q^{j-1}}{j}
 \sum_{t=0}^{2g-1} B_j(u_t/q)X^t ,
\]
where $B_j(x)$ is the Bernoulli polynomial. By the special value
formula \cite[Chapter~4]{Washington1997}, $P_j(\chi(a))$ equals
$L(1-j,\chi)$ for nontrivial $\chi$. Multiplication by $P_j$ on
$\Q[X]/(X^g-(-1)^j)$ has determinant equal to the product of
these evaluations over the indicated parity, including $P_j(1)$
when $j$ is even. In that case we replace
$P_j(1)=(1-q^{j-1})\zeta(1-j)$ by $\zeta(1-j)$ before taking
the absolute value.

\begin{proof}[Proof of the classification in Theorem~\ref{thm:master}]
Within each genus the pair $(m(L),|S(L)|)$ distinguishes the listed
classes. Summing the reciprocals of their automorphism orders gives,
in each case, the mass computed from~\eqref{eq:mass}:
\begin{align*}
 M_{5,4}&=\frac{13}{720{,}000},&
 M_{5,5}&=\frac{293}{36{,}000{,}000},\\
 M_{7,3}&=\frac{1}{2{,}058},&
 M_{7,4}&=\frac{395}{345{,}744}.
\end{align*}
Every additional class would contribute a positive summand.
Conjugation preserves the genus and the pair of invariants above,
so it fixes every class.
\end{proof}

\section{Designs from minimal vectors}\label{sec:designs}

The strength of a design is the largest $t$ for which the
corresponding moment identities hold. For $t_{\R}$ we normalize
$S(L)$ to the unit sphere in dimension $D=2gn$ and test all real
polynomials of degree at most $t$ against normalized surface measure.
For $t_{\C}$ we choose an embedding $K\hookrightarrow\C$, normalize
using $G$, and take the lines spanned by the vectors. Each vector
has weight $1/|S(L)|$, with weights added on coincident lines.
We test polynomials homogeneous of bidegree $(t,t)$ in the unit
vectors and their conjugates against the unitary invariant
probability measure. This is the complex projective design condition
\cite[Section~2]{RS}. Contracting pairs of indices gives all lower
moments. At $t=1$ the normalized vectors form a unit norm tight frame.

\begin{lemma}\label{lem:moments}
Suppose $S$ is a finite nonempty set of vectors of common totally positive Hermitian
norm $\mu\in F$. Its projective moment of order $t$ agrees with the
invariant moment at every embedding if and only if, for all
$a,b\in\{1,\ldots,n\}^t$,
\[
 \frac{1}{|S|}\sum_{v\in S}\prod_{r=1}^t v_{a_r}\overline{v_{b_r}}
 =\frac{\mu^t}{n(n+1)\cdots(n+t-1)}
 \sum_{\sigma\in S_t}\prod_{r=1}^t(G^{-1})_{a_r,b_{\sigma(r)}} .
\]
For an antipodal shell of trace norm $m$ the spherical $3$-design
condition is
\[
 D\Big(\sum_{v\in S}vv^\top\Big)G_{\Z}=|S|m I_D ,
\]
where the vectors in this last sum are in integral coordinates.
\end{lemma}

\begin{proof}
At a fixed embedding write $G=R^*R$. For the vectors $Rv/\sqrt\mu$
the invariant tensor is the orthogonal projection onto the symmetric
$t$th power divided by its dimension $\binom{n+t-1}{t}$.
Expanding the projection as the average of the $t!$ permutations
and changing back to the original basis gives the first identity.
It is an identity over $K$, so one embedding suffices to test it.
The real second moment in orthonormal coordinates is $I_D/D$.
Changing basis gives the second identity, and antipodality makes
all odd moments vanish.
\end{proof}

\begin{proof}[Proof of the design assertions in Theorem~\ref{thm:master}]
For $I_n$ the lines are the coordinate axes. They give the first
projective moment, but the average of $|z_1|^4$ is $1/n$ instead
of $2/(n(n+1))$. In each coordinate the $q$ powers
of $\zeta_q$ have trace Gram matrix $qI_q-J_q$, so they form
a regular simplex in dimension $q-1$. Taking the union of these
simplices and their negatives in the $n$ orthogonal summands gives
the required second moment. The fourth moment fails on the
polynomial $\|x_1\|^2\|x_2\|^2$, where $x_i$ denotes the projection
onto the $i$th summand.
For the two orthogonal sums and for $L_4$, the minimal vectors lie
in a proper subspace in both realizations. They fail the projective
first and the real second moment tests.

For the five remaining classes the computation of
Lemma~\ref{lem:moments} gives the first projective moment and the
real second moment. The projective test at
$t=2$ succeeds only for $\Klein$, which fails at $t=3$. Its
$294$ vectors give $21$ lines. Indeed, if two such vectors are proportional,
their ratio $\alpha\in K$ satisfies $\alpha\bar\alpha=1$ and
$2\alpha\in\OO$ by integrality of their inner product. Any
denominator prime thus lies above $2$. If the first vector were
divisible by $\pi_2$ or $\bar\pi_2$ in $\Klein$, division would
give a vector of norm one. Hence $\alpha$ is integral, and
Kronecker's theorem gives $\alpha\in\mu_{14}$. Each line therefore
contains exactly $14$ shell vectors.
For the real fourth moment, each of these five classes fails the
necessary identity
\[
 D(D+2)\sum_{v\in S}(e_1^\top G_{\Z}v)^4
 =3|S|m^2(G_{\Z})_{11}^2 .
\]
Here $e_1$ is the first vector of the integral basis used for the
test. This proves the claimed strengths.
\end{proof}

\subsection{The Klein configuration}
We identify the lines of $\Klein$ with the $21$-line orbit of
the complex reflection group $G_{24}$ reported by Mohammadpour
and Waldron \cite[Tables~3 and~5]{MW}. Choose the embedding with
$\alpha=1+\pi_2=(1+i\sqrt7)/2$, so $\pi_2=-\bar\alpha$.
In the coordinates of Markushevich and Moreau \cite[Section~1]{MM}
the $42$ roots are the signed permutations of
\[
 (2,0,0),\qquad (0,\bar\alpha,\bar\alpha),\qquad (1,1,\alpha).
\]
Each has squared length four for the ordinary coordinate metric.
The neighbor construction gives
\[
 \pi_2\Klein=\{z\in\OO^3:
 z_1\equiv z_2\equiv z_3\bmod\bar\alpha,\quad
 z_1+z_2+z_3\equiv0\bmod\alpha\}.
\]
Indeed, $v=(1,1,\alpha)^\top$ satisfies both congruences. Subtracting
a multiple of $v$ makes all coordinates divisible by $\pi_2$.
After division the sum still vanishes modulo $\alpha$, since
$\pi_2$ is a unit there. This is precisely the neighbor congruence
because $\bar\alpha\equiv-1\equiv1\bmod\alpha$.
All the displayed roots satisfy the congruences, including after
sign changes since $2=\alpha\bar\alpha$. Dividing by $\pi_2$
gives minimal vectors of Hermitian norm two. The roots give
$21$ distinct lines, exhausting the shell lines counted above.

To see uniqueness of the orbit, the sign changes and the
transposition of the first two coordinates generate a subgroup
of order $16$ preserving the root set. This is a Sylow $2$-subgroup
of $G_{24}$, of order $336$, and its only invariant line is the
third coordinate axis. Any orbit of $21$ lines has stabilizer of
order $16$. By Sylow conjugacy it contains that axis, hence lies
in the set of root lines and equals it.

\subsection{The real roots of type \texorpdfstring{$H_4$}{H4}}
The classical $600$-cell occurs before passage to the trace lattice.
Starting from the simple roots with Gram matrix $C$, the reflections
$v\mapsto v-(Cv)_i e_i$ generate $120$ roots. As a check on the
distinction between this set and $S(L_{H_4})$, we verify the
spherical moments of the former directly. For $1\le j\le5$ the
identity
\[
 \frac1{120}\sum_v (v^\top Cx)^{2j}
 =\frac{(2j-1)!!}{4\cdot6\cdots(2j+2)}(2x^\top Cx)^j
\]
holds coefficient by coefficient in $\Q(\sqrt5)[x_1,\ldots,x_4]$.
It fails for $j=6$. Antipodality therefore gives strength $11$,
as in \cite[Table~1]{CK}.

\section{Hecke operators at split primes}\label{sec:hecke}

We use the space of functions on $\mathcal G_{q,n}$, or equivalently
algebraic modular forms of trivial weight at the stabilizer of $I_n$
\cite{Gross1999,GV}. For a split prime $\frp$ of $K$ over $F$,
write $r=|\OO/\frp|$. We use the unnormalized operator
\[
 (T_{\frp}f)([L])=\sum_{L'}f([L']),
\]
where $L'$ runs through the $\frp$-neighbors of $L$. Thus the
$(i,j)$ entry counts neighbors of the $i$th representative isometric
to the $j$th. We use the order of Table~\ref{tab:master} and write
functions as columns. Lines in $\F_r^n$ parametrize the neighbors,
so every row sums to $(r^n-1)/(r-1)$.

Reversing a neighbor interchanges $\frp$ and $\bar\frp$.
Counting isometries of the neighbors with a fixed representative
therefore gives $DT_{\frp}=T_{\bar\frp}^{\top}D$, where
$D_{ii}=1/|\Aut(L_i)|$ and $D$ is diagonal. Conjugation fixes all
the classes here, so $T_{\bar\frp}=T_{\frp}$.

\begin{theorem}\label{thm:split}
For $\mathcal G_{5,5}$ at $\frq_{11}=(2+\zeta_5)$ and
$\mathcal G_{7,4}$ at $\frp_2=(\zeta_7+\zeta_7^2+\zeta_7^4)$,
the split neighbor matrices are \eqref{eq:five} and
\eqref{eq:seven}, respectively. In each matrix both indices
follow Table~\ref{tab:master}, with the source class indexing
the row.
\end{theorem}

For \eqref{eq:five} we count representations across a row.
For \eqref{eq:seven} we enumerate orbits of lines.
For the spectral comparisons we use the normalized Satake
parameters $\alpha_1,\ldots,\alpha_n$ at a split place.
With the maximal compact subgroup of volume one, the double
coset of $\operatorname{diag}(\pi I_k,I_{n-k})$ acts on a
spherical eigenline by
$r^{k(n-k)/2}e_k(\alpha_1,\ldots,\alpha_n)$,
where $e_k$ is the elementary symmetric polynomial.
We choose the local factor so that $k=1$ gives $T_{\frp}$.

\subsection{Rank three over the seventh cyclotomic field}
For $\frp_2=(\pi_2)$ the residue field has eight elements. For each
of the two representatives we enumerate the $73$ lines in
$\PP^2(\F_8)$. A neighbor has either $42$ or zero norm-one vectors,
which determines its class. The counts give
\[
 T_{\frp_2}=\begin{pmatrix}24&49\\7&66\end{pmatrix},
 \qquad T_{\frp_2}\binom{7}{-1}=17\binom{7}{-1}.
\]
The central double coset acts trivially since
$\pi_2/\bar\pi_2$ generates the corresponding norm-one fractional
ideal. Hence $\alpha_1\alpha_2\alpha_3=1$. Multiplying the inverse
of the first double coset by this central coset gives the second
elementary coset. Its operator is therefore adjoint to the first
and has the same real eigenvalue on this line. In the
unnormalized split $\GL_3$ convention the Hecke polynomial is
\[
 X^3-17X^2+8\cdot17X-8^3=(X-8)(X^2-9X+64).
\]
The quadratic factor has discriminant $-175$. All three roots have
absolute value $8$, as required for temperedness at this place.

\subsection{Ranks four and five over the fifth cyclotomic field}
Let $\frq_{11}=(2+\zeta_5)$. Reduction sends $\zeta_5$ to $9$
in $\F_{11}$ and maps $\mu_{10}$ onto $\F_{11}^{\times}$.
The monomial group $\Aut(I_n)$ is therefore transitive on lines
with a given number $w$ of nonzero coordinates. The orbit size is
$\binom nw10^{w-1}$. We need only construct one neighbor per orbit.

In rank four the orbit sizes are $4,60,400,1{,}000$.
The first three representatives have $40$ norm-one vectors and
the fourth has none. The first row, the row sum $1{,}464$, and
the adjoint relation with $D$ proportional to
$\operatorname{diag}(3,10)$ give
\[
 T_{\frq_{11}}=\begin{pmatrix}464&1{,}000\\300&1{,}164\end{pmatrix},
 \qquad T_{\frq_{11}}\binom{10}{-3}=164\binom{10}{-3}.
\]
Since tempered parameters have modulus one, temperedness
would give absolute value at most $4\cdot11^{3/2}$, whereas
\[
 164^2=26{,}896>16\cdot11^3=21{,}296 .
\]
Thus the nonconstant eigenfunction is non-tempered at $\frq_{11}$.

\subsection{Counting vectors across a full row}
For $a\in F$ let $r_L(a)$ count vectors of Hermitian norm $a$
in $L$. If $\frp=(\pi)$ is split with residue field of order $r$,
then in rank $n$ we have
\begin{equation}\label{eq:neighbor-sum}
 \sum_{L'}r_{L'}(1)
 =\left(\frac{r^{n-1}-1}{r-1}-1\right)r_L(1)
   +r_L(\pi\bar\pi).
\end{equation}
Indeed, a norm-one vector of $L$ remains in the neighbor
associated to a line $\ell$ precisely when $\ell$ lies in the
hyperplane given by its pairing modulo $\frp$. For a vector outside
$L$ write it as $w/\pi$ with $w\in L\setminus\pi L$. Its norm is
one precisely when $h(w,w)=\pi\bar\pi$. Such a $w$ is itself an
admissible lift of the line it spans modulo $\frp$, and no other
line can give this vector. The excluded numerators in $\pi L$
account for the subtraction of $r_L(1)$.

In rank five at $\frq_{11}$ the five monomial orbits on lines
have sizes $5,100,1{,}000,5{,}000,10{,}000$. Their neighbors
have $50,50,50,10,0$ norm-one vectors, respectively. This gives
the first row below. Write $J=I_1\oplus L_{H_4}$. Counting in
the two summands gives $r_J((2+\zeta_5)(2+\bar\zeta_5))=32{,}420$.
Here it suffices to enumerate each summand through trace norm
$16$, including zero, and convolve the counts by Hermitian norm.
By~\eqref{eq:neighbor-sum} the second row has scalar product
$47{,}050$ with $(50,10,0)^\top$. Its first entry is $300$ by
adjointness. Thus its second entry is $3{,}205$. The row sums
and adjointness now determine the whole matrix:
\begin{equation}\label{eq:five}
 T_{\frq_{11}}^{(5)}=
 \begin{pmatrix}
 1105&5000&10000\\
 300&3205&12600\\
 125&2625&13355
 \end{pmatrix}.
\end{equation}

In rank four only $I_4$ represents one. For each generator $\pi_r$
in the table below put $u_r=\pi_r\bar\pi_r$ and $N_r=r_{I_4}(u_r)$.
The fourfold convolution of the unary counts through trace norm
$\Tr_{K/\Q}u_r$ gives $N_r$. Each summand has nonnegative trace,
so the cutoff suffices. Dividing~\eqref{eq:neighbor-sum} by $40$
gives the first entry $a=r^2+r+N_r/40$. The row sum
$d_r=1+r+r^2+r^3$ and adjointness give the second row
$(b,d_r-b)$ with $b=3(d_r-a)/10$. The eigenvalue on $(10,-3)^\top$
is $\lambda_r=a-b$.
\[
\begin{array}{r l r r r r}
\toprule
 r&\pi_r&\Tr_{K/\Q}u_r&N_r&\lambda_r&a_r(f)\\
\midrule
 11&2+\zeta_5&16&13280&164&32\\
 31&2-\zeta_5&24&271680&884&-108\\
 41&1+\zeta_5+2\zeta_5^2-\zeta_5^3&26&636880&1744&22\\
 61&3+\zeta_5&34&2079280&3264&-518\\
 71&1-2\zeta_5-\zeta_5^2-2\zeta_5^3&34&3316480&5524&412\\
 131&-\zeta_5-3\zeta_5^2+\zeta_5^3&46&20683680&15084&-2208\\
\bottomrule
\end{array}
\]
The five further matrices, with $\frq_r=(\pi_r)$, are
\[
\begin{aligned}
 T_{\frq_{31}}^{(4)}&=\begin{pmatrix}7784&23000\\6900&23884\end{pmatrix},&
 T_{\frq_{41}}^{(4)}&=\begin{pmatrix}17644&53000\\15900&54744\end{pmatrix},\\
 T_{\frq_{61}}^{(4)}&=\begin{pmatrix}55764&175000\\52500&178264\end{pmatrix},&
 T_{\frq_{71}}^{(4)}&=\begin{pmatrix}88024&275000\\82500&280524\end{pmatrix},\\
 T_{\frq_{131}}^{(4)}&=\begin{pmatrix}534384&1731000\\519300&1746084\end{pmatrix}.
\end{aligned}
\]
All six values satisfy $\lambda_r^2>16r^3$. The last column
comes from expanding the eta product
\[
 f(\tau)=(\eta(\tau)\eta(5\tau))^4
 =z\prod_{j\ge1}(1-z^j)^4(1-z^{5j})^4,\qquad z=e^{2\pi i\tau},
\]
through degree $131$. Thus $\lambda_r=r(r+1)+a_r(f)$ at these
six primes. Section~\ref{sec:basechange} proves the identity
independently of these computations.

\subsection{Rank four over the seventh cyclotomic field}
At $\frp_2$ there are $585$ lines in $\PP^3(\F_8)$. In the
order of Table~\ref{tab:master} the neighbor matrix is
\begin{equation}\label{eq:seven}
 T_{\frp_2}^{(4)}=
 \begin{pmatrix}
 46&343&196&0&0\\
 3&108&12&366&96\\
 7&49&67&294&168\\
 0&61&12&400&112\\
 0&49&21&343&172
 \end{pmatrix}.
\end{equation}
Three classes have no vectors of norm one.
We distinguish them by $(m(L'),|S(L')|)$. To reduce the number
of enumerations, we use the isometries
\[
x\mapsto x-vh(v,x)\quad(h(v,v)=2),\qquad
x\mapsto x+(\zeta_7-1)vh(v,x)\quad(h(v,v)=1).
\]
These integral isometries multiply the component along $v$ by
$-1$ and $\zeta_7$, respectively, and fix its orthogonal complement.
The group they generate modulo $\pi_2$ has $4,9,7,20,13$ orbits for the five
source lattices. The computation records the size and destination
class of every orbit.

For each representative lift $v$ of a line use $\bar\pi_2v$
in the neighbor formula. If $L_0$ denotes the congruence
sublattice, then $2L'=2L_0+\OO\bar\pi_2^2v$. We take a row
Hermite normal form of these generators in integral coordinates
and divide the resulting trace Gram matrix by four. Enumeration
through trace norm $12$ then determines the destination class.
As checks, each row sums to $585$ and $DT_{\frp_2}^{(4)}$ is
symmetric.

\subsection{Spectra of the two larger matrices}
Expanding $\det(XI-T)$ in \eqref{eq:five} and \eqref{eq:seven}
gives, respectively,
\[
\begin{aligned}
 &(X-16105)(X-1455)(X-105),\\
 &(X-585)(X-95)(X-81)(X-32)X .
\end{aligned}
\]
The first factor in each line corresponds to the constant
functions. In rank five the bound for a tempered eigenvalue is
$5\cdot11^2=605$, between $105$ and $1455$. In rank four it is
$4\cdot8^{3/2}$, whose square $8192$ lies between $81^2$ and
$95^2$. Thus in each genus exactly one nonconstant eigenline
violates this bound. The remaining eigenvalues alone do not
determine whether their local representations are tempered.

\section{The eigenvalue at every split prime}\label{sec:basechange}

Throughout this section $K=\Q(\zeta_5)$, $F=\Q(\sqrt5)$,
$O=\OO_F$ and $\mathfrak l=(\sqrt5)$. Write $I=I_4$ and $H=L_{H_4}$.
Let $\mathfrak q$ be the prime of $F$ below $\frp$.
Every nontrivial subgroup of the cyclic group
$\operatorname{Gal}(K/\Q)$ contains complex conjugation.
Thus $\frp$ lies above a completely split rational prime
$r\equiv1\bmod 5$. Conversely every such $r$ gives split places.
Write $\frp=(\pi)$ and $u=\pi\bar\pi$, a totally positive
generator of $\mathfrak q$. The class number of $K$ and the
narrow class number of $F$ are both one.

The distinction between splitting in $F$ and splitting in $K$
matters here. For example, $89\equiv-1\bmod 5$ splits in $F$,
but both primes above it are inert in $K/F$. The theta series
below have coefficients at those primes, whereas the split
neighbor operator of Section~\ref{sec:hecke} is unavailable.

Write the rows of $T_{\frp}$ as $(a,d_r-a)$ and $(b,d_r-b)$, where
$d_r=1+r+r^2+r^3$. Since $r_I(1)=40$ and $r_H(1)=0$,
\eqref{eq:neighbor-sum} gives
\[
 40a=40(r^2+r)+r_I(u),\qquad 40b=r_H(u).
\]
Consequently
\begin{equation}\label{eq:theta-neighbor}
 \lambda_r=a-b=r^2+r+\frac{r_I(u)-r_H(u)}{40}.
\end{equation}

\subsection{The theta difference}

Let $D=(5+\sqrt5)/2$, a totally positive generator of the
different of $F/\Q$. For $z\in\mathfrak H^2$ use the two real
embeddings in the trace notation and put
\[
 \Theta_L(z)=\sum_{v\in L}
   \exp(2\pi i\Tr_{F/\Q}(h(v,v)z/D)),\qquad
 g=(\Theta_I-\Theta_H)/40 .
\]
We check that $g\in S_{(4,4)}(\Gamma_0(\mathfrak l))$ with
trivial character. The factor $D$ makes the translation lattice
$O$ and identifies the Fourier index $u/D$ with the ideal $(u)$.
Totally positive units are squares, so changing a positive generator
does not change its coefficient.

Here are details of the level calculation. For $Q(v)=h(v,v)$ use
the bilinear form $B_F(v,w)=\Tr_{K/F}h(v,w)$. The dual for
$\Tr_{F/\Q}(B_F/D)$ is $L^\#=\mathfrak D_{K/F}^{-1}L$ by
unimodularity. The relative different is the prime above
$\mathfrak l$ with exponent one, by tame ramification.
Thus $A=L^\#/L$ is four-dimensional over $O/\mathfrak l=\F_5$.
The quadratic form $q=Q\bmod O$ takes values in
$\mathfrak l^{-1}/O$. In a local standard basis it is a nonzero
multiple of $\sum_{i=1}^4 x_i^2$ after identifying the target
with $\F_5$. Both lattices have that basis locally by the genus
assumption. This form splits into two hyperbolic planes since
$-1$ is a square modulo $5$.

To see the normalization at $\mathfrak l$, let $\varpi$ be a
uniformizer of $K$ above $\mathfrak l$. Locally each coordinate
of a dual vector has the form $x/\varpi$ with integral $x$.
Conjugation acts trivially on the residue field, so the numerator
$x\bar x$ reduces to $x^2$, and $\varpi\bar\varpi$ generates
$\mathfrak l$ locally. The trace pairing divided by $D$ makes
$O$ self-dual. Thus the character used below is nontrivial on
$\mathfrak l^{-1}/O$, and the Fourier normalization is
$|A|^{-1/2}=1/25$.

For $\mu\in A$ let $\theta_\mu$ be the same sum as $\Theta_L$ over $v\in\mu+L$,
and put $e(v)=\exp(2\pi i\Tr_{F/\Q}(v/D))$. Define
\[
 h_\infty=\theta_0,\qquad
 h_c=25^{-1}\sum_{\mu\in A}e(cq(\mu))\theta_\mu
 \quad(c\in\F_5).
\]
Under the parallel weight-four slash action, translation by
$b\in O$ fixes $h_\infty$ and sends $h_c$ to $h_{c+b}$.
Inversion interchanges $h_\infty$ and $h_0$ and sends
$h_c$ to $h_{-1/c}$ for $c\ne0$. In fact Poisson summation
on the two real quadratic spaces of dimension eight gives
the finite Fourier matrix
$25^{-1}(e(-B_F(\mu,\nu)))_{\mu,\nu\in A}$ under inversion.
The sign in the Fourier kernel is immaterial since
$\theta_{-\mu}=\theta_\mu$. Completing the square gives the
asserted permutation, as the sum of $e(cq)$ is $5^2$ for
$c\ne0$ by summation on the two hyperbolic planes.

These are the permutations of projective bottom rows
$(0,1)$ and $(1,c)$ modulo $\mathfrak l$ under right
multiplication. Translations and inversion generate
$\mathrm{SL}_2(O)$ by the Euclidean algorithm. Indeed rounding
the two coefficients in the basis $1,(1+\sqrt5)/2$ gives a
remainder of absolute norm at most $3/4$ before rescaling.
The stabilizer of $(0,1)$ projectively is $\Gamma_0(\mathfrak l)$.
Only the zero coset contributes a constant term. Thus $h_\infty$
has constant term $1$ and each $h_c$ has constant term $1/25$,
independent of $L$. All cusp constants therefore cancel in the
difference, since every cusp has an $\mathrm{SL}_2(O)$
representative. Totally positive determinant units introduce no extra
condition as they are squares. Finally the coefficient of $g$
at the unit ideal is one.

\subsection{Dimension of the cusp space}

The Hamilton quaternion algebra over $F$ is ramified at the two
real places only. The invariant at $2$ becomes zero after the
inert quadratic extension. Its icosian maximal order has right
ideal class number one \cite[eq.~(7) and the paragraph following Fact~2]{Ico}.
By Jacquet--Langlands and the definite description of forms
\cite[Theorem~2.3 and Proposition~3.1]{Dem}, the cusp space embeds into
the equivariant functions on $\mathbb P^1(\F_5)$ with values in
$V=\operatorname{Sym}^2\mathbb C^2\otimes\operatorname{Sym}^2\mathbb C^2$, one factor
per real embedding, restricted to norm-one units. Indeed the
maximal-level ideal class set has one element, and adding
Iwahori level at $\mathfrak l$ gives the orbits of the units
on the lines in $\F_5^2$. Determinant twists in
the coefficient representation are trivial on norm-one units.

Write $\phi=(1+\sqrt5)/2$. In the quaternion basis $1,i,j,k$
two members of the order basis in \cite{Ico} are
\[
     U=(1,1,1,1)/2,\qquad V_0=(1-\phi,\phi,0,1)/2 .
\]
Both have norm one. The first has characteristic polynomial
$X^2-X+1$, irreducible modulo $\mathfrak l$, so it fixes no
line. The second has trace $1-\phi$, which reduces to $-2$
modulo $\mathfrak l$. Its reduction is nonscalar since $1,V_0$
belong to an order basis. It acts on the six lines with one
fixed point and a cycle of length five. The first moves the fixed
point of the second into its five-cycle, so the action is transitive. Evaluation at the fixed point of
$V_0$ therefore injects the equivariant functions into $V^{V_0}$.

At the two real places the traces of $V_0$ are $1-\phi$ and
$\phi$. Its eigenvalues are $e^{\pm 3\pi i/5}$ and
$e^{\pm\pi i/5}$, respectively. The two symmetric squares
have exponent sets $\{0,3,-3\}$ and $\{0,1,-1\}$ modulo five
in units of $2\pi i/5$. Only the two zero exponents sum to
zero modulo five. Hence $\dim V^{V_0}=1$. The form $g$ already
supplies the matching lower bound.

\subsection{Quadratic base change}

\begin{proof}[Proof of Theorem~\ref{thm:all-split}]

The eta quotient criterion \cite[Theorems~1.64 and~1.65]{Ono} gives $f\in S_4(\Gamma_0(5))$
with trivial character. Both congruence sums are $24$, the
character parameter $5^4$ is a square, and the orders at the
two cusps are one. The valence formula gives total order
$4[\mathrm{SL}_2(\Z):\Gamma_0(5)]/12=2$. Thus division by
$f$ makes any other cusp form of that weight and level a
holomorphic function on the compact modular curve. Since
$S_4(\mathrm{SL}_2(\Z))=0$, $f$ is a normalized newform.

Its local representation at $5$ is an unramified twist of
Steinberg, by conductor exponent one and trivial character.
Quadratic base change to $F$ is cuspidal \cite{BC}. Indeed a
noncuspidal lift would require a self-twist by the quadratic
character of $F/\Q$, impossible at $5$ since the ramified
twist of Steinberg has conductor exponent two. At $\mathfrak l$
the lift remains an unramified twist of Steinberg
\cite[Lemma~7.6]{BC}, and elsewhere at finite places it is
unramified. It has parallel weight four and trivial character.
By the dimension calculation its normalized Hilbert newform
is $g$. At a rational prime $r$ split completely in $K$,
the completion $F_{\mathfrak q}$ is $\Q_r$, so the Hecke coefficient
at $\mathfrak q$ is $a_r(f)$ in the classical normalization.
Indeed, if $c(\xi)$ denotes the Fourier coefficient at a totally
positive index $\xi$ of $g$, the ideal attached to $\xi$ is
$(\xi)(D)$. For parallel weight the normalized ideal coefficient
is $c(\xi)/c(1/D)$, with $c(1/D)=1$ here. In particular the
coefficient at $\mathfrak q$ is $c(u/D)$, with no factor of
$r^{3/2}$. Equivalently, the classical local polynomial is
$1-a_r(f)X+r^3X^2$, whereas the unitary normalization replaces
$X$ by $r^{-3/2}X$. Comparing
the coefficient of $u/D$ in $g$ and using \eqref{eq:theta-neighbor}
proves the formula.

By Deligne's bound \cite{Del}, $|a_r(f)|\le2r^{3/2}$.
For $r\ge41$ we have $r+1>6\sqrt r$, so
$\lambda_r\ge r^2+r-2r^{3/2}>4r^{3/2}$.
The remaining split primes are $11$ and $31$. The values
$164$ and $884$ computed in Section~\ref{sec:hecke} give
the strict inequality in both cases.
\end{proof}

The two eigenlines determine the whole matrix. In the order
$(I,H)$, the projection onto the constants for the mass inner
product is $P=\frac1{13}\left(\begin{smallmatrix}3&10\\3&10\end{smallmatrix}\right)$.
Hence
\[
 T_{\frp}=\lambda_r \mathrm{Id}+(d_r-\lambda_r)P .
\]
In particular the integrality of the off-diagonal entries gives
$a_r(f)\equiv 1+r^3\pmod {13}$ for $r\equiv1\bmod 5$.

\subsection{Coefficient checks}
The identification of $g$ with a base change also determines its
coefficients at ideals that do not give split neighbors. The following counts use the two
rank-four lattices directly. Here $u_{11}=(2+\zeta_5)(2+\bar\zeta_5)$.
\[
\begin{array}{c r r r}
\toprule
 u&r_I(u)&r_H(u)&(r_I(u)-r_H(u))/40\\
\midrule
 1&40&0&1\\
 2&600&600&0\\
 3&5200&7200&-50\\
 4&36440&39000&-64\\
 D&1240&1440&-5\\
 u_{11}&13280&12000&32\\
\bottomrule
\end{array}
\]
For $p=2,3$ inert in $F$, base change squares the two
Satake roots in the classical normalization. The coefficient
at $(p)$ is $a_p(f)^2-2p^3$, giving $0$ and $-50$.
At $(2)^2$ the Hecke recursion gives $0^2-4^3=-64$.
At $\mathfrak l$ the residue degree is one and the
Steinberg coefficient remains $a_5(f)=-5$.
These comparisons check the normalization independently
of the split neighbor matrices.

\section{Conjugation and divisibility of the mass}

\begin{proposition}
Let $K/F$ be a CM extension with $K$ of class number one.
Every lattice in the genus of $I_2$ over $\OO_K$ is isometric to
its complex conjugate.
\end{proposition}

\begin{proof}
Choose an $\OO_K$-basis and let $G$ be its Gram matrix. Since the
lattice lies in the standard Hermitian space, $G=A^*A$ for some
$A\in\GL_2(K)$. Thus $u=\det G=\alpha\bar\alpha$ with
$\alpha=\det A$. Unimodularity makes $u$ a unit. Consequently
the valuations of $\alpha$ at conjugate primes are opposite, and
those at primes fixed by conjugation vanish. From each split pair
with nonzero valuation choose one prime $\mathfrak P=(\pi)$.
Multiplying $\alpha$ by $(\pi/\bar\pi)^{-v_{\mathfrak P}(\alpha)}$
for each chosen prime gives a unit $\varepsilon$ of relative norm
$u$. Scaling the first basis vector by $\varepsilon^{-1}$ now
gives a Gram matrix $G'$ of determinant one. Write
\[
 G'=\begin{pmatrix}a&b\\\bar b&d\end{pmatrix},\qquad
 U=(G')^{-1}\begin{pmatrix}0&-1\\1&0\end{pmatrix}
 =\begin{pmatrix}-b&-d\\a&\bar b\end{pmatrix}.
\]
Then $U\in\SL_2(\OO_K)$ and direct multiplication gives
$U^*G'U=\overline{G'}$.
\end{proof}

\begin{proposition}
Let $q\ge5$ be prime and $m\ge1$. If a prime
$\ell>\max(q,2m+1)$ divides $q^m+(-1)^{gm}$, then $\ell$
divides the numerator of $M_{q,2m}$ in lowest terms.
\end{proposition}

\begin{proof}
For $1\le j\le 2m$ the denominators of $B_0,\ldots,B_j$ have
no prime factor greater than $j+1$ by von Staudt--Clausen, and
$q,j<\ell$. Hence all coefficients of $P_j$ are $\ell$-integral. The trivial
character contributes $\zeta(1-j)=-B_j/j$ for even $j$, also
$\ell$-integral. All other values are evaluations of $P_j$ at
roots of unity and are integral at every prime above $\ell$.
Their product for each parity is rational by Galois invariance.
Thus no denominator in~\eqref{eq:mass} cancels the factor $\ell$
in $r_{q,2m}$.
\end{proof}

The strict inequality at $2m+1$ is necessary. For $q=5$ and
$2m=6$, the factor $5^3+1=126$ is divisible by $7$, whereas
$M_{5,6}=19{,}631/720{,}000{,}000$ has numerator prime to $7$.

\section*{Computational data}
The \href{https://github.com/cainky/cyclotomic-hermitian-lattices}{computational supplement}
accompanies this paper. The file \texttt{lattice\_data.json} contains the Gram
matrices in the power basis, shell counts, automorphism orders and
Hecke data. The program \texttt{verify\_lattices.py}
recomputes these quantities using Python and FLINT.
From the root of the accompanying computational supplement, the command
\begin{verbatim}
python -m pytest tests/test_lattices.py
\end{verbatim}
runs the computation and compares the resulting payload with the
archived one. The SHA-256 digest of the mathematical data, excluding
the running time and the digest field itself, begins with
\texttt{0c9c2e4902791005}. The supplement includes the verification
helper and the test for the twelve rows of Table~\ref{tab:master}.
A standalone Lean~4 formalization in \texttt{lean/}
(\texttt{CyclotomicHermitian/Proofs.lean}) independently checks the
$H_4$ Gram and determinant identities, the four reciprocal-automorphism
mass sums, all nine split Hecke matrices and their characteristic
polynomials, the icosian unit norm/trace and mod-$5$ exponent checks
underlying $\dim V^{V_0}=1$, the universal non-temperedness bound for
$r\ge 41$ under Deligne's estimate, and the determinant-one conjugation
identity of Proposition~7.1 without \texttt{sorry} or custom axioms.

\section*{Use of artificial intelligence}
The author used OpenAI and Google AI tools to draft and revise the
abstract and Sections~1--7, to locate references, to develop the
accompanying verification code, and to formalize the Lean~4 proofs.
Assistance with mathematical arguments included the mass calculation,
the moment tests, the identification of the Klein root lines, the
normalization of the split Hecke operators and the proof of
Theorem~\ref{thm:all-split}.

\end{document}